\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[letterpaper,textwidth=15.65cm,textheight=22.55cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,needspace}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi
\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\numberwithin{equation}{section}

\newcommand{\R}{\mathbb R}

\usepackage{esint,bm,mathrsfs}
\DeclareMathOperator{\supp}{supp}

\title[Universal projection directions]{Universal Projection Directions of Upper Box Dimension Zero}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\makeatother
\date{}
\hypersetup{pdftitle={Universal Projection Directions of Upper Box Dimension Zero},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng}}

\begin{document}
\begin{abstract}
For every $1\le k<d$ we construct a nonatomic probability $\nu$ on $G(d,k)$ with compact support of upper box dimension zero such that, for each analytic set $E\subset\R^d$, $\dim_H\Pi_V E=\min(k,\dim_H E)$ for $\nu$-almost every $V$. The same law preserves the lower Hausdorff dimension of every finite nonzero Borel measure up to the target dimension.
\end{abstract}
\maketitle

\section{Introduction}
How few directions suffice for the dimension conclusion of the Marstrand--Mattila projection theorem \cite{M}?
For each fixed $0<s<1$, Fiedler and Stull \cite[Proposition~4(1)]{FS} construct a planar direction set of lower box dimension zero and packing dimension $s$ containing a dimension-preserving direction for each $s$-Ahlfors regular source. For general analytic sources their construction of zero lower box dimension \cite[Theorem~5]{FS} gives a Bourgain-type bound. Here we seek the full dimension formula in every dimension, almost surely under a single law supported on a set of upper box dimension zero. The exceptional directions may depend on the source.

Write $\Pi_V$ for orthogonal projection onto $V$ and $d_*(\sigma)=\inf\{\dim_H F:F\text{ Borel},\ \sigma(F)>0\}$.
\begin{theorem}
For $1\le k<d$ there exists a nonatomic probability $\nu$ on the Grassmannian $G(d,k)$ with $\overline{\dim}_{\rm B}\supp\nu=0$ such that
\[
 \dim_H\Pi_V E=\min(k,\dim_H E),\qquad
 d_*((\Pi_V)_\#\sigma)=\min(k,d_*(\sigma))
\]
almost surely for each fixed analytic $E$ and each fixed finite nonzero positive Borel measure $\sigma$ on $\R^d$.
\end{theorem}
The construction uses the discrete projection theorem of Cohen, Shmerkin, Wang and Zakharov \cite{CSWZ}. At each resolution we need a positive spread parameter, but it may tend to zero. We choose the spacings of free digits only after fixing the thresholds in that theorem. Section 3 bounds the mass lost at singular scales, and Section 4 chooses gaps tending to infinity. Section 5 groups spatial cubes by mass to rule out bad projections. Section 6 passes to general sources by countable restrictions.

\section{Finite-scale projection input}
Let $D=k(d-k)$, identify $\theta\in[0,1]^D$ with a matrix and put $\pi_\theta(x,y)=x+\theta y$ on $\R^k\times\R^{d-k}$. This differs from projection onto $V_\theta=(\ker\pi_\theta)^\perp$ by an invertible target map. We construct $\mu$ on the parameter cube and set $\nu=\Phi_\#\mu$ for $\Phi(\theta)=V_\theta$. Write $|F|_\delta$ for the number of dyadic $\delta$-cubes meeting $F$.

We recall the consequence of \cite[Definition 1.5 and Theorem 1.7]{CSWZ} with target dimension $k$ (use $d-k$ for their index and restrict to $[0,1]^D\subset[-1,1]^D$). A scale $r\in[\delta,1]$ is singular at $\theta$ for a set if its intersection with $B(\theta,r)$ lies in the $\beta r$-neighborhood of a model affine hyperplane. We will allow all hyperplanes, which includes those with rank-one normals. A direction family of dyadic $\delta$-cubes is spread out with parameters $\beta,C$ if every subfamily whose union has at least $\ell$ singular dyadic scales at every point, tested against that union, has relative cardinality at most $C2^{-\beta\ell}$.

For fixed $\beta>0$, $0<t<k$ and loss $\eta>0$, there exist $\epsilon>0$ and a small-scale threshold such that the following holds below it. Suppose the family is spread out with constant $\delta^{-\epsilon}$ and $P$ is a $\delta$-separated set in the spatial unit cube with
\[
 |P\cap B(x,r)|\le\delta^{-\epsilon}r^t|P|\quad(r\ge\delta).
\]
At least a fraction $1-\delta^\epsilon$ of the direction cubes are good. In each good cube all $P'\subset P$ of size at least $\delta^\epsilon|P|$ have projected covering number at least $\delta^{\eta-t}$ up to dimensional constants. Varying the parameter within a cube changes projected positions by $O_d(\delta)$, which only changes covering numbers by a bounded factor.

\section{A finite branching estimate}
Fix $b=2^B\ge32\sqrt D$. Choose infinitely many active levels in base $b$. At each such level every coordinate independently takes digit zero or $b-1$ with equal probability. All other digits are zero. Let $\mu$ denote the law and $L=2^D$. If $a_N$ counts active levels through depth $N$, each allowed cylinder has mass $L^{-a_N}$. Dyadic boundaries are null by independence. At resolution $\delta=2^{-j}$ all occupied cubes have equal mass. Indeed for $j=BN+v$, $0<v<B$, the first bit of the next digit already determines each free choice, while $v=0$ specifies just the first $N$ digits.

Suppose every block of $M$ consecutive levels in the first $N=\lfloor j/B\rfloor$ contains an active level. Set
\[
 K=M(B+1),\quad H=B(M+3)+\lceil\log_2(2\sqrt D)\rceil+3,
 \quad c=-\log_2(1-1/L),
\]
\[
 \beta_M=\min\{b^{-M}/(32\sqrt D),c/K,1/2\},\qquad C_M=2^{\beta_M H}.
\]
\begin{lemma}
If each point of a Borel subset $\Theta$ of the support has at least $\ell$ singular scales relative to $\Theta$ with parameter $\beta_M$, then $\mu(\Theta)\le C_M2^{-\beta_M\ell}$.
\end{lemma}
\begin{proof}
At such a scale $r$ take $h=\lceil\log_b(2\sqrt D/r)\rceil$. The depth-$h$ cylinder through the point lies inside the ball. If $h\le N-M$, choose the first active $n$ in the next $M$ levels. Its parent has side $s=b^{1-n}>rb^{-M}/(2\sqrt D)$. The centers of the $L$ children are corners of a cube of side $(1-1/b)s$. Their range along any unit normal is at least that side, so one center has distance at least $(1-1/b)s/2$ from the hyperplane. Even after subtracting the child radius $\sqrt D s/(2b)$ the distance is at least $s/4>\beta_M r$. That child misses $\Theta$.

At most $H$ dyadic scales have $h>N-M$, by substituting $r=2^{-i}$, $0\le i\le j$. Each active level accounts for at most $K$ others, since $n-M\le h<n$ and at most $B+1$ values of $i$ give one $h$. Every retained depth-$N$ path therefore passes at least $(\ell-H)_+/K$ active parents missing a child. Give the root weight one. At an inactive level the unique child inherits its parent weight $W$. At an active level divide $W$ equally among all $L$ children if all meet $\Theta$. Otherwise give each child meeting $\Theta$ weight $W/(L-1)$ and every other child zero. Child weights sum to at most $W$, so the total at depth $N$ is at most one. With $m=(\ell-H)_+/K$, every retained cylinder satisfies
\[
 W(C)\ge L^{-a_N}(1-1/L)^{-m}=\mu(C)(1-1/L)^{-m}.
\]
Summing over these cylinders gives $\mu(\Theta)\le 2^{-cm}\le C_M2^{-\beta_M\ell}$.
\end{proof}
Let $\mathcal F$ consist of the occupied cubes and $\mathcal F_U$ of those with $\mu(Q\cap U)>0$, where $U$ is Borel and $\mu(U)>0$. Equal masses give $|\mathcal F_U|/|\mathcal F|\ge\mu(U)$. For $\mathcal G\subset\mathcal F_U$ restrict its union to the support, obtaining $\Theta$. Each singular scale of the union at a point of $\Theta$ remains singular there for $\Theta$. Hence under the $\ell$-scale hypothesis,
\[
 \frac{|\mathcal G|}{|\mathcal F_U|}
 =\frac{\mu(\Theta)}{|\mathcal F_U|/|\mathcal F|}
 \le\frac{C_M}{\mu(U)}2^{-\beta_M\ell}.
\]

\section{Choosing the levels}
Enumerate all rational pairs $0<u_i<t_i<k$. For each $M$ and $i\le M$ obtain $\epsilon_{M,i}$ and the threshold in the discrete theorem for $\beta_M,t_i,\eta_i=(t_i-u_i)/2$. Choose integers $1\le J_1<J_2<\cdots$ so that whenever $j\ge J_M$ all these thresholds hold and
\[
 2^{j\epsilon_{M,i}}\ge M C_M j^{10}\qquad(i\le M).
\]
This is possible for each finite list. Set $m(j)=M$ on $[J_M,J_{M+1})$, and one before $J_1$. Starting at $n_0=0$, take $n_{a+1}=n_a+m(Bn_a)$ and activate exactly the positive $n_a$. If $n_a\le N$, then $Bn_a\le j$ and $n_{a+1}-n_a=m(Bn_a)\le m(j)$. Thus every block of $m(j)$ consecutive levels through $N$ contains an active level. Since $m(j)\to\infty$, for any integer $L_0>0$ there is an index $a_0$ beyond which every gap has length at least $L_0$. Hence $a_N\le a_0+1+N/L_0$. Letting first $N$ and then $L_0$ tend to infinity gives $a_N/N\to0$. To pass from the base-$b$ scales to all radii, let $b^{-N-1}<r\le b^{-N}$. Each occupied depth-$(N+1)$ cylinder fits in a cube of side $r$. If $\mathcal N_r$ denotes this covering number, then
\[
 0\le\frac{\log\mathcal N_r(\supp\mu)}{\log(1/r)}
 \le\frac{a_{N+1}\log L}{N\log b}\longrightarrow0.
\]
As $a_N\to\infty$ there are no atoms.

\section{Excluding bad projections}
Fix a listed pair $(u,t)$ and a $t$-Frostman probability $\sigma$ in the unit cube, so $\sigma(B(x,r))\le C_\sigma r^t$. Let $G_j$ consist of parameters for which at most $\delta^{-u}$ target cubes of side $\delta=2^{-j}$ capture mass at least $j^{-2}$. All projected supports lie in a common bounded box. Thus only finitely many collections of target cubes need be tested at each $j$. For each union $A$ the function $\theta\mapsto\int\mathbf{1}_A(\pi_\theta x)\,d\sigma(x)$ is Borel by joint measurability, proving that $G_j$ is Borel.

Fix $\theta$ and a Borel set $F$ with $\dim_H F<u$ and $(\pi_\theta)_\#\sigma(F)=m>0$. At each starting index $J$ take a dyadic cover of $F$ with side lengths at most $2^{-J}$ and total $u$-cost less than one. Such covers follow by replacing each ball by a bounded number of dyadic cubes of comparable size. If $A_j$ is the union of cubes at level $j$ and $n_j$ their number, then
\[
 \sum_{j\ge J}n_j2^{-ju}<1,\qquad
 m\le\sum_{j\ge J}(\pi_\theta)_\#\sigma(A_j).
\]
Thus each $n_j\le2^{ju}$. For $J$ so large that $\sum_{j\ge J}j^{-2}<m$, at least one $A_j$ captures mass at least $j^{-2}$. As $J$ is arbitrary, $\theta\in\limsup_jG_j$.

Suppose this limsup has positive $\mu$-mass. The first Borel--Cantelli lemma then implies $\sum_j\mu(G_j)=\infty$, so $\mu(G_j)\ge j^{-2}$ infinitely often. Discard spatial $\delta$-cubes with mass below $\delta^{d+2}$, losing $O_d(\delta^2)$. Sort the others into $O_d(j)$ bins of masses in $[a,2a)$. For each bad parameter one bin supplies at least $c_d j^{-3}$ captured mass. Pigeonholing the corresponding Borel events gives a common bin and a set $U\subset G_j$ of mass at least $c'_dj^{-3}$ with this property.

Let $P$ be its cube centers and $P_\theta$ those whose cubes meet the captured preimage in positive mass. Then
\[
 |P_\theta|\gtrsim j^{-3}/a\gtrsim j^{-3}|P|,\quad
 |P\cap B(x,r)|\lesssim_d C_\sigma j^3r^t|P|,\quad
 |\pi_\theta P_\theta|_\delta\lesssim_d\delta^{-u}.
\]
Distinct dyadic centers are $\delta$-separated and $|P'|_\delta=|P'|$ for every subset. The bin carries mass between $c_dj^{-3}$ and one. Thus
\[
 \frac{c_d j^{-3}}{2a}\le |P|\le\frac1a,\qquad
 a|P\cap B(x,r)|\le\sigma(B(x,(1+\sqrt d)r))\lesssim_d C_\sigma r^t
\]
for $r\ge\delta$. The lower bound on $|P|$ gives the spatial estimate. Each selected cube contributes at most $2a$ captured mass and projecting its center costs $O_d(\delta)$.

For $M=m(j)$ the selected direction family has constant $O_d(C_M j^3)$. The choice of $J_M$ absorbs this, the spatial constant and the inverse fraction of $P_\theta$ into $\delta^{-\epsilon_{M,i}}$ for all large $j$. Indeed $j\ge J_i$ ensures $i\le M$, and $M C_Mj^{10}$ dominates each of the three losses since $Mj^7\to\infty$ and $C_M\ge1$. In a good cube choose $\theta\in U$. The lower bound $\gtrsim\delta^{-(u+t)/2}$ contradicts the last displayed estimate. Thus the limsup is null.

\section{Passage to sets and measures}
Let $0<u<t<\min(k,\dim_H E)$ be rational. By the analytic-set version of Frostman's lemma \cite{M}, there is a compact $K\subset E$ supporting a $t$-Frostman probability $\sigma_K$. Translating and dilating into the unit cube preserves this condition with a modified constant. Since $\pi_\theta$ is linear, the corresponding projected sets differ by the same dilation and a translation in the target, so their Hausdorff dimensions agree.

Outside the null set obtained for this pair, every Borel set of positive projected $\sigma_K$-mass has dimension at least $u$. In particular the compact set $\pi_\theta K$ has full projected mass. It follows that
\[
 u\le\dim_H\pi_\theta K\le\dim_H\pi_\theta E\le\min(k,\dim_H E).
\]
Take the union of the exceptional sets for this countable family of pairs, choosing one compact set per pair. Letting $u$ increase proves the formula for this fixed $E$.

For rational $0<t<\min(k,d_*(\sigma))$ put $A_j=\{x:\sigma(B(x,2^{-j}))>2^{-jt}\}$. Open balls make the mass function lower semicontinuous by Fatou's lemma. Thus $A_j$ is open. A maximal disjoint family of these balls centered in $A_j$ has at most $2^{jt}\sigma(\R^d)$ members and their triples cover $A_j$. For every $s>t$ the resulting $s$-costs are summable, so $\limsup A_j$ is Borel of dimension at most $t$ and is $\sigma$-null.

The sets $E_{J,m}=B(0,m)\setminus\bigcup_{j\ge J}A_j$ therefore cover almost all the mass. If $x\in E_{J,m}\cap B(y,r)$ and $2r\le2^{-J}$, choose $2^{-j-1}<2r\le2^{-j}$. Then
\[
 \sigma(E_{J,m}\cap B(y,r))\le\sigma(B(x,2^{-j}))\le2^{-jt}<(4r)^t.
\]
For larger radii use finiteness. Normalize and rescale each nonzero restriction. A set of positive projected mass has positive mass for some projected restriction, so the countable family of pairs and restrictions gives the required lower bound. When either source dimension is zero its formula follows directly from Lipschitz continuity. The opposite inequality follows by taking compact positive-mass subsets and projecting. To identify the direction measure, let $A_\theta=[I_k\ \theta]$. The orthogonal projection matrix and its relation to our coordinate projection are
\[
 \Pi_{V_\theta}=A_\theta^*(I_k+\theta\theta^*)^{-1}A_\theta,\qquad
 A_\theta\Pi_{V_\theta}=A_\theta .
\]
The restriction of $A_\theta$ to its row space is invertible, so both projected dimensions agree, also for measures since the target isomorphism preserves Borel sets and their dimensions. The matrix formula gives a Lipschitz chart on the compact cube, and $V_\theta$ is the graph of $\theta^*$, which makes the chart injective. Its pushforward $\nu=\Phi_\#\mu$ therefore has no atoms. Its support is the compact image of $\supp\mu$ and inherits upper box dimension zero by the Lipschitz covering estimate. All exceptional sets have been taken separately for each source.\qed

\Needspace{23\baselineskip}
\section*{Lean formalization}
Lean 4 source files associated with this paper are available in the
\href{https://github.com/alizeisnotalice/Lean-Formalizations/tree/ea6b0cd6089ef444866945ed41199c188524dce1/universal-projection-directions-of-upper-box-dimension-zero}{Lean-Formalizations repository}. The files include auxiliary results and results stated under explicit hypotheses. The two comparison targets for Theorem 1.1 and Lemma 3.1 have passed independent local Lean 4 verification; the repository records their exact scope.

\section*{Declaration of AI use}
The authors used OpenAI Codex for mathematical reasoning, proof development, literature searches, drafting, revision and \LaTeX{} typesetting. In particular, Codex assisted with the counting of active levels and the exceptional-set argument for projections. The authors take full responsibility for the content of this paper.

\end{document}